\documentclass[11pt]{article}

\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Interaction Energies of Planar Bodies of Constant Width},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\energy}{\mathcal E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}

\title{Interaction Energies of Planar Bodies of Constant Width}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study the interaction energy obtained by integrating a function of
the distance between two points over all pairs in a planar convex body
of constant width one. For each $0<t\leq 1$, the Reuleaux triangle
uniquely minimizes this energy up to rigid motions when the kernel is
$(t-|x-y|)_+$. The energy difference is at least $t^3/1250$ times the
excess area. Positive superposition gives the same unique minimizer
for every nonzero nonnegative, nonincreasing, convex radial profile
integrable on the unit disk. This includes the Riesz kernels
$|x-y|^{-s}$ throughout the range $0<s<2$. The proof reduces the
comparison to a disk with three equally spaced circular caps. As the
inradius increases, the tips of the caps recede. We prove that the
energy nevertheless increases strictly by comparing the potentials on
the expanding and contracting parts of the boundary. The key estimate
controls the mean distance of the expanding boundary from the incircle
when weighted by the outward normal velocity. Comparison with disk
potentials then reduces the argument to estimates at the two scales
$t=1/4$ and $t=3/4$.
\end{abstract}



\section*{Statements and Declarations}

\noindent\textbf{Data availability.}
All bounds used in the proofs follow from exact inequalities given
in the text. No external datasets are required.

\clearpage
\section{Introduction}

The Blaschke--Lebesgue theorem \cite{Blaschke,Lebesgue} states that
the Reuleaux triangle has the least area among planar convex bodies of
a given constant width. An interaction energy assigns a weight to each
pair of points according to their distance. Constant weight gives the
square of the area. We show that the same extremal body persists when
one gives greater weight to nearby pairs according to any nonnegative,
nonincreasing, convex function of distance.

A convex body is a compact convex subset of $\R^2$ with nonempty
interior. Write $|K|$ for its area and $h_K(u)=\max_{x\in K}x\cdot u$
for its support function. We normalize the width by requiring
\[
 h_K(u)+h_K(-u)=1\qquad (|u|=1).
\]
Write $B(c,s)$ for the closed disk of radius $s$ centered at $c$ and
$B_s=B(0,s)$. Let $R$ be the intersection of the three unit disks
centered at the vertices of an equilateral triangle of side one.
For any bounded measurable set $D$ and $t>0$, put
\[
 J_t(D)=\int_D\int_D(t-|x-y|)_+\dd y\dd x,
 \qquad v_+=\max\{v,0\}.
\]

\begin{theorem}\label{thm:main}
Let $K$ be a planar convex body of constant width one. For every
$0<t\leq 1$,
\begin{equation}\label{eq:main}
 J_t(K)-J_t(R)\ \geq\ \frac{t^3}{1250}\bigl(|K|-|R|\bigr)\ \geq\ 0.
\end{equation}
For each fixed $t$ in this range, $J_t(K)=J_t(R)$ if and only if $K$
is the image of $R$ under a rigid motion.
\end{theorem}

The scale factor in \eqref{eq:main} has the correct order at zero.
Indeed, writing $g_D(z)=|D\cap(D+z)|$ for the covariogram and changing
variables gives
\[
 \frac{J_t(D)}{t^3}=\int_{B_1}(1-|z|)g_D(tz)\dd z
 \ \longrightarrow\ \frac{\pi}{3}|D|
 \qquad (t\downarrow 0)
\]
by continuity of translations in $L^1$. Gasparyan \cite{Gasparyan}
obtained an explicit formula for $g_R$. Our comparison will use only
disk potentials.

\begin{corollary}\label{cor:kernels}
Suppose $f:(0,1]\to[0,\infty)$ is nonincreasing and convex, with
$\int_0^1 u f(u)\dd u<\infty$. For $K$ as in Theorem~\ref{thm:main},
let
\[
 \energy_f(K)=\int_K\int_K f(|x-y|)\dd y\dd x.
\]
Then
\begin{equation}\label{eq:general}
 \energy_f(K)-\energy_f(R)
 \ \geq\ \frac{3}{625}\bigl(|K|-|R|\bigr)\int_0^1 u f(u)\dd u.
\end{equation}
If $f$ is not identically zero, $R$ is the unique minimizer up to rigid
motions. In particular, this holds for $f(u)=u^{-s}$ for every $0<s<2$.
\end{corollary}

\subsection*{Geometric reduction and the role of the inradius}

Bogosel \cite[Sections~2 and~6]{Bogosel} constructs inside $K$ a disk
of radius equal to its inradius $r$, together with three circular caps.
For nonnegative, nonincreasing, convex kernels, his angular comparison
\cite[Theorem~6.6]{Bogosel} minimizes the energy at fixed $r$ by spacing
the caps equally. He also proves global minimization by $R$ for all
sufficiently small positive Riesz exponents \cite[Corollary~6.11]{Bogosel}.
We give the reduction for $(t-u)_+$ in Section~\ref{sec:geometry}.

The equally spaced bodies $E_r$ interpolate between $R$ and $B_{1/2}$.
Their incircles expand while their tips move toward the center, so the
family is not nested. The main step here is to prove that $J_t(E_r)$
increases strictly with $r$ at every scale. The first variation involves
the difference of two integrals of the boundary potential, weighted by
the positive and negative parts of the normal velocity. A containing
unit disk bounds the potential from above on the contracting arcs.
On the expanding arcs we compare with a disk inside the incircle.
We control the loss from moving the observation point off the incircle
by averaging the displacement against the positive normal velocity
(Section~\ref{sec:velocity}). This estimate reduces the comparison to
two scales, $1/4$ and $3/4$
(Section~\ref{sec:potential}). In Section~\ref{sec:conclusion} we
integrate the first variation and pass to general kernels.

\section{Reduction to three equally spaced caps}\label{sec:geometry}

We record the circular cap construction of
\cite[Lemma~2.3]{Bogosel}, including the containing disks needed for
the potential estimate. Put $e_\phi=(\cos\phi,\sin\phi)$ and
\[
 r_0=1-\frac{1}{\sqrt3},\qquad H=\frac{\pi}{6}.
\]

\subsection{The concentric disks and the contact directions}

A body $K$ of constant width one has diameter one. Projection along a
chord bounds its length by one, and points on opposite support lines
are at least one unit apart. Moreover,
\begin{equation}\label{eq:completion}
 K=\bigcap_{y\in K}B(y,1).
\end{equation}
Indeed, if $x\notin K$, take a unit vector $u$ with
$x\cdot u>h_K(u)$ and choose $y\in K$ minimizing $y\cdot u$. Then
$(x-y)\cdot u>1$.

Translate a smallest enclosing disk to $B_q$. Such a disk exists
because $c\mapsto\max_{x\in K}|x-c|$ is continuous and tends to
infinity as $|c|\to\infty$. We have $1/2\leq q\leq 1$. Put $r=1-q$.
The support inequalities $h_K(u)=1-h_K(-u)\geq r$ give $B_r\subset K$.
Conversely, if $B(c,s)\subset K$, then
\[
 h_K(u)=1-h_K(-u)\leq 1-s+c\cdot u.
\]
Thus $K\subset B(c,1-s)$ and $s\leq r$, proving that $r$ is the
inradius. If $q=1/2$, the two disks coincide and $K=B_{1/2}$.

Suppose $q>1/2$. The origin lies in the convex hull of
$K\cap\partial B_q$. Otherwise a unit vector has strictly positive
scalar product with all contacts, uniformly by compactness. Moving
the center a short distance along this vector decreases squared
distances in a neighborhood of the contacts. On the compact remainder
the distances are uniformly less than $q$, contradicting minimality.
By the planar Carath\'eodory theorem, three contacts suffice. Two
antipodal contacts would be more than one unit apart, so we may choose
three points $q e_{\alpha_j}$ whose triangle contains the origin in
its interior.

Number these points counterclockwise, with
$\alpha_1<\alpha_2<\alpha_3<\alpha_4=\alpha_1+2\pi$, and put
$\delta_j=\alpha_{j+1}-\alpha_j$. Each gap is less than $\pi$ and at
least one is at least $2\pi/3$. The chord inequalities
$2q\sin(\delta_j/2)\leq 1$ therefore give $q\sqrt3\leq 1$. Define
\begin{equation}\label{eq:parameters}
 h=\arccos\frac{1}{2q},\qquad a=2h,\qquad
 q=\frac{1}{2\cos h}.
\end{equation}
We have $r_0\leq r<1/2$ and $0<h\leq H$. The chord inequalities now
read $\delta_j\leq\pi-a$. Subtracting the other two gaps from $2\pi$
shows that
\begin{equation}\label{eq:gaps}
 2a\leq\delta_j\leq\pi-a\qquad (1\leq j\leq 3).
\end{equation}

\subsection{The circular arcs}

\begin{lemma}\label{lem:arc}
A unit disk containing the endpoints of a unit circular arc of angle
less than $\pi$ contains the whole arc.
\end{lemma}

\begin{proof}
Let $C$ be the center of the arc, $D$ the center of the disk, and
$A,B$ the endpoints. Expanding the disk inequalities at $A,B$ and
using affinity gives
\[
 2(C-D)\cdot(p-C)\leq -|C-D|^2\qquad (p\in[A,B]).
\]
As $0<|p-C|\leq 1$, the inequality persists on replacing $p-C$ by
$(p-C)/|p-C|$. Thus $C+(p-C)/|p-C|$ belongs to the disk, and these
points trace the arc.
\end{proof}

For the cap with axis $e_0$, parametrize the upper boundary by
\begin{equation}\label{eq:arc}
 x(z)=-q e_a+e_{a-z},\qquad 0\leq z\leq h.
\end{equation}
It runs from $r e_a$ to $q e_0$, since $q(e_0+e_a)=e_h$. Its reflection
across the axis gives the lower boundary. We have
\begin{equation}\label{eq:radius}
 |x(z)|^2=r^2+2q(1-\cos z),\qquad
 \det(x(z),x'(z))=-(1-q\cos z)<0.
\end{equation}
Thus the polar angle decreases strictly from $a$ to zero. The cap
consists of the radial intervals from $\partial B_r$ to the two arcs.
Rotate it to the three axes $e_{\alpha_j}$ and denote the union of
the caps and $B_r$ by $S$. The angular interiors are disjoint by
\eqref{eq:gaps}. Each arc has both endpoints in $K$, so
Lemma~\ref{lem:arc} and \eqref{eq:completion} put all the arcs in $K$.
Convexity then gives $S\subset K$.

For any three axes with gaps at least $2a$, let $G$ be the set of
angles at circular distance at least $a$ from every axis. We claim
\begin{equation}\label{eq:containing}
 S=\bigcap_{\phi\in G} B(-q e_\phi,1).
\end{equation}
Each disk contains $B_r$. The distance from its center to a tip at
angular separation $\gamma\in[a,\pi]$ from $\phi$ is
$2q\cos(\gamma/2)\leq 1$. Lemma~\ref{lem:arc} and radial filling
therefore give inclusion in each disk. Conversely, every outer radial
endpoint of $S$ lies on one of the indicated circles. For an exposed
point of $\partial B_r$ use its polar angle. For a point on a cap
use the angle of the join with the incircle on the same side, as in
\eqref{eq:arc}. Both join angles belong to $G$. The origin lies in
the interior of every disk, so points farther out on the same ray lie
outside the selected disk. This proves \eqref{eq:containing}. In
particular, $S$ is convex and at each boundary point there is a
containing unit disk through that point.

Let $E_r$ denote the configuration with axes at $0,2\pi/3,4\pi/3$,
and put $E_{1/2}=B_{1/2}$. The three directions midway between
successive axes belong to $G$, so \eqref{eq:containing} gives support
value $r$ there. Since these unit vectors sum to zero, adding the
three support inequalities for any inscribed disk bounds its radius
by $r$. Hence $E_r$ has inradius $r$.

When $r=r_0$, \eqref{eq:gaps} forces equal gaps and $G$ consists of
the three directions opposite the axes. The disk centers in
\eqref{eq:containing} are then the tips themselves, so $E_{r_0}=R$
in these coordinates. Since $K$ has diameter one and contains the
tips, it lies in these same disks. We conclude that
\begin{equation}\label{eq:rigidity}
 r=r_0\quad\Longrightarrow\quad K\text{ is congruent to }R.
\end{equation}

To see directly that $R$ has width one, let $A,B,C$ be its vertices.
The two half-arcs meeting opposite $A$ form the unit arc centered at
$A$ from $B$ to $C$. For any unit vector $u$ on the shorter angular
interval from $B-A$ to $C-A$, the point $A+u$ maximizes projection
on $u$. The vertex $A$ minimizes it. Indeed, the disks centered at
$B,C$ give $(x-A)\cdot(B-A)\geq 0$ and $(x-A)\cdot(C-A)\geq 0$
for $x\in R$, and $u$ is a nonnegative combination of these two
directions. The three intervals of length $\pi/3$ and their negatives
cover the circle.

\subsection{Comparison at fixed inradius}

\begin{proposition}[Bogosel {\cite[Lemma~6.5 and Theorem~6.6]{Bogosel}}]
\label{prop:angular}
For $K,S,E_r$ as above and $t>0$,
\begin{equation}\label{eq:reduction}
 J_t(K)\geq J_t(S)\geq J_t(E_r),\qquad |K|\geq |S|=|E_r|.
\end{equation}
For $r=1/2$ we take $S=K$.
\end{proposition}

\begin{proof}
Inclusion and nonnegativity give the first energy inequality. The area
of $S$ is independent of the angles because the caps have disjoint
interiors. Assume $r<1/2$ and let $C$ denote the portion of the cap at
zero outside $B_r$. Taking $-\pi<\phi\leq\pi$, each $\rho e_\phi\in C$
satisfies
\[
 |\phi|\leq a,\quad r\leq\rho\leq q,\quad
 \rho\cos(a-|\phi|)\leq r,\quad q\cos a\leq r.
\]
The projection bound follows from the supporting line at the nearer
join in \eqref{eq:containing}. Also $q\cos a=1/(2q)-q\leq 1-q$.

Fix $\rho e_\phi,\sigma e_\psi\in C$ and vary the separation $\delta$
of the axes in $[2a,2\pi-2a]$. Put
\[
 \theta=\delta+\psi-\phi,\qquad
 D(\delta)=|\rho e_\phi-\sigma e_{\delta+\psi}|.
\]
We have $0\leq\theta\leq 2\pi$ and claim that
$\cos\theta\leq\min\{\rho/\sigma,\sigma/\rho\}$. In fact, for
$w=\min\{\theta,2\pi-\theta\}\geq a$ we have $\cos w\leq r/q$.
If $w<a$, then
\[
 \begin{cases}
 (a-\phi)+(a+\psi)\leq w & \text{if }\theta=w,\\
 (a+\phi)+(a-\psi)\leq w & \text{if }\theta=2\pi-w.
 \end{cases}
\]
In either case $a-|\phi|$ and $a-|\psi|$ are at most $w$. The
projection bounds put both radii in $[r,r/\cos w]$, proving the claim.

In the interior of the interval $D>0$. Differentiating
$D^2=\rho^2+\sigma^2-2\rho\sigma\cos\theta$ gives
\[
 D''=-\frac{\rho^2\sigma^2}{D^3}
 \left(\cos\theta-\frac{\rho}{\sigma}\right)
 \left(\cos\theta-\frac{\sigma}{\rho}\right)\leq 0.
\]
Continuity extends concavity to the closed interval. Hence
$(t-D)_+$ is convex in $\delta$, as is its integral $F(\delta)$
over the two points in $C\times C$. The disk interactions and the
self-interactions of the caps are independent of their positions.
The three remaining pairs contribute $2\sum_{j=1}^3 F(\delta_j)$.
By Jensen's inequality this is at least $6F(2\pi/3)$.
\end{proof}

\section{Normal velocity and its weighted integrals}\label{sec:velocity}

For $r_0<r<1/2$, abbreviate $E=E_r$ and write
\[
 A(r)=|E_r|,\qquad U_t(x)=\int_E(t-|x-y|)_+\dd y.
\]
Let $V$ denote the outward normal velocity of $\partial E$ as $r$
increases, and let $\dd s$ denote arc length. We first recall the
velocity and area formulas of \cite[Lemma~6.1, equations~(6.5)--(6.7)]{Bogosel}.

\begin{lemma}\label{lem:variation}
The functions $A(r)$ and $J_t(E_r)$ are continuous on $[r_0,1/2]$
and differentiable in the interior, where
\begin{equation}\label{eq:variation}
 A'(r)=\int_{\partial E} V\dd s,\qquad
 \frac{\mathrm d}{\mathrm dr}J_t(E_r)=2\int_{\partial E} VU_t\dd s.
\end{equation}
On the exposed incircle $V=1$. On each of the six half-caps, with $z$
as in \eqref{eq:arc},
\begin{equation}\label{eq:velocity}
 V(z)=\cos z-2\cot h\sin z
     =\frac{\sin(m-z)}{\sin m},\qquad
 m=\arctan\left(\frac{\tan h}{2}\right)\in(0,h).
\end{equation}
\end{lemma}

\begin{proof}
Write the boundary as $p(r,\phi)e_\phi$. By \eqref{eq:radius} the
polar angle on each arc has a smooth inverse up to its endpoints.
On the exposed incircle $p=r$. On compact subintervals of
$(r_0,1/2)$ the derivatives in $r$ on these pieces are uniformly
bounded. The join angles move monotonically and the formulas agree
at each join. Thus $p$ is locally Lipschitz in $r$ uniformly in
$\phi$. At fixed $r$ we may differentiate the radial upper limits
for almost every angle and apply dominated convergence. Taking the
determinant of the radial velocity and the angular tangent gives
$p\,\partial_r p\dd\phi=V\dd s$. In the double integral the kernel
is continuous and bounded, and the two upper limits give equal
contributions by symmetry. This proves \eqref{eq:variation}. The
radial functions converge at $r_0$ by \eqref{eq:arc}, and at $1/2$
by $B_r\subset E_r\subset B_q$, giving continuity at both endpoints.

On the upper arc $\dd s=\dd z$ and the outward normal is $e_{a-z}$.
By \eqref{eq:parameters}, $\mathrm dr/\mathrm dh=-q\tan h$ and $a=2h$.
Thus the derivative
of the center $-q e_a$ with respect to $r$ is
$e_a+2\cot h\,e_{a+\pi/2}$. The derivative of the unit radius vector
in \eqref{eq:arc} is tangential. Taking the scalar product with the
normal gives \eqref{eq:velocity}, which holds on the other arcs by
symmetry.
\end{proof}

Put $V_+=\max\{V,0\}$, $V_-=\max\{-V,0\}$ and define
\[
 P=\frac16\int_{\partial E}V_+\dd s,\qquad
 N=\frac16\int_{\partial E}V_-\dd s,\qquad \lambda=\frac NP.
\]
For $\xi=H-h$, one sixth of the exposed incircle length is $I=2r\xi$.
Integration of \eqref{eq:velocity} gives
\begin{align*}
 p_+&=\int_0^m V(z)\dd z=\tan(m/2)
     =\frac{\sin h}{\sqrt{1+3\cos^2 h}+2\cos h},\\
 D_0&=\int_0^h V(z)\dd z=\sin h-2\cot h(1-\cos h)
     =\frac{(1-\cos h)^2}{\sin h}.
\end{align*}
Consequently
\begin{equation}\label{eq:mass}
 P=p_++I,\qquad N=p_+-D_0,\qquad
 A'(r)=6(P-N)=6(I+D_0)>0.
\end{equation}
In particular $A(r)$ increases strictly from $|R|=(\pi-\sqrt3)/2$
to $\pi/4$. The first value follows by adding three unit sectors of
angle $\pi/3$ and subtracting twice the area of the equilateral triangle.

\begin{lemma}\label{lem:averages}
For $r_0<r<1/2$,
\begin{equation}\label{eq:averages}
 \lambda\leq 0.75,\qquad \lambda A(r)\leq 0.54,\qquad
 \frac{1}{6P}\int_{\partial E}V_+(|x|-r)\dd s\leq 0.01.
\end{equation}
\end{lemma}

\begin{proof}
All terminating decimals in the proof denote exact rational numbers.
We use $3.14<\pi<22/7$ and $1.732<\sqrt3<97/56$.

\smallskip
\noindent\emph{Ratio of the integrated speeds.}
At $h=H$,
\[
 \frac{D_0}{p_+}=(7-4\sqrt3)(\sqrt{13}/2+\sqrt3)>\frac14,
\]
since the factors exceed $1/14$ and $7/2$, respectively. The function
$p_+$ increases with $h$ and $p_+(H)<0.15$. Moreover,
\[
 0\leq\frac{\mathrm dD_0}{\mathrm dh}
 =2(1-\cos h)-\frac{\cos h(1-\cos h)}{1+\cos h}
 \leq 0.27 .
\]
Comparison with the values at $H$ and $r>0.42$ give
\[
 0.75P-N=D_0-\tfrac14 p_++0.75I
 \geq -0.27\xi+1.5r\xi\geq 0.36\xi.
\]
As $P\leq 0.15+\xi$, we obtain
\begin{equation}\label{eq:ratio}
 \lambda\leq 0.75-\frac{0.36\xi}{0.15+\xi}.
\end{equation}

\smallskip
\noindent\emph{Area factor.}
When $\xi\geq 0.05$, \eqref{eq:ratio} gives $\lambda\leq 0.66$ and
hence $\lambda A(r)\leq 0.66\pi/4<0.54$. When $\xi\leq 0.05$, use
$D_0\leq D_0(H)=(2-\sqrt3)^2/2<0.04$, $I\leq \xi$ and
$\mathrm dr/\mathrm d\xi=q\tan h\leq 1/3$. By \eqref{eq:mass} the
derivative of $A$ with respect to $\xi$ is at most $2(0.05+0.04)$
on this interval. Integration from $\xi=0$ gives
\[
 A(r)\leq \frac{\pi-\sqrt3}{2}+2\xi(0.05+0.04)<0.72,
\]
which suffices since $\lambda\leq 0.75$.

\smallskip
\noindent\emph{Mean distance from the incircle.}
The exposed incircle contributes zero. On a half-cap,
\[
 |x(z)|-r=\frac{2q(1-\cos z)}{|x(z)|+r}
 \leq \frac{q}{2r}z^2\leq 0.7z^2,
\]
since $q/(2r)\leq 1/[2(\sqrt3-1)]$. We have $m<2/7$. Indeed,
integrating $\sec^2 v\geq 1+v^2$ yields
$\tan(2/7)\geq 2/7+(2/7)^3/3>1/(2\sqrt3)\geq\tan m$.
For $0\leq v\leq 2/7$ we have $0.98v\leq v-v^3/6\leq\sin v\leq v$.
Using $P\geq p_+$ and \eqref{eq:velocity}, we obtain
\begin{align*}
 \frac{1}{6P}\int_{\partial E}V_+(|x|-r)\dd s
 &\leq 0.7\frac{\int_0^m z^2\sin(m-z)\dd z}
                       {\int_0^m\sin(m-z)\dd z}\\
 &\leq \frac{0.7}{0.98}\,\frac{m^4/12}{m^2/2}
 \leq \frac{10}{1029}<0.01 .\qedhere
\end{align*}
\end{proof}

\section{Comparison of the boundary potentials}\label{sec:potential}

Fix $r_0<r<1/2$. Normalize both contributions to the first variation
by the total positive velocity,
\[
 L(t)=\frac{1}{6P}\int_{\partial E} V_+U_t\dd s,\qquad
 M(t)=\frac{1}{6P}\int_{\partial E} V_-U_t\dd s.
\]
Then \eqref{eq:variation} becomes
\begin{equation}\label{eq:first}
 \frac{\mathrm d}{\mathrm dr}J_t(E_r)=12P\bigl(L(t)-M(t)\bigr).
\end{equation}

\subsection{Comparison with disks}

Let $W_c(t)$ be the potential of a disk of radius $c$ evaluated at a
boundary point. A ray from that point at angle $\beta$ to the inward
normal cuts a chord of length $2c\cos\beta$ for $|\beta|\leq\pi/2$.
Thus polar integration about the boundary point gives
\begin{equation}\label{eq:disk}
 W_c(t)=\int_0^{\min\{t,2c\}}(t-u)u\,2\arccos\left(\frac{u}{2c}\right)\dd u.
\end{equation}
We use the constants
\[
 b=0.42,\qquad \eps=0.01,\qquad \tau=\frac14,\qquad T=\frac34.
\]
In particular $b<r_0$ and $T<2b$.

\begin{lemma}\label{lem:disks}
For $0<t\leq 1$,
\begin{align}
 M(t)&\leq \frac34\,t^3\left(\frac{\pi}{6}-\frac{t}{12}\right),
   \label{eq:upper}\\
 L(t)&\geq W_b(t)-\eps\min\{t^2,\pi b^2\}.
   \label{eq:lower}
\end{align}
For $T\leq t\leq 1$ we also have
\begin{equation}\label{eq:slope}
 M(t)\leq M(T)+0.54(t-T).
\end{equation}
\end{lemma}

\begin{proof}
At every point of the contracting arcs, \eqref{eq:containing} supplies
a unit disk through the point containing $E$. Hence $U_t(x)\leq W_1(t)$
there. As $2\arccos(u/2)\leq\pi-u$ for $0\leq u\leq 1$, we obtain
\[
 M(t)\leq \lambda W_1(t)
 \leq \frac34\int_0^t(t-u)u(\pi-u)\dd u,
\]
which is \eqref{eq:upper}. For $t\geq T$, the pointwise increase of
the kernel is at most $t-T$. Thus
$M(t)-M(T)\leq\lambda A(r)(t-T)$, proving \eqref{eq:slope} by
Lemma~\ref{lem:averages}.

For $x\in\partial E$, put $e=x/|x|$, $x_0=re$ and
$\Delta=|x|-r$. The disk $D_x=B((r-b)e,b)$ is contained in $B_r$
and tangent to its boundary at $x_0$. Its potential at $x_0$ is
$W_b(t)$. Moving the observation point to $x$ reduces this potential
by at most $\pi b^2\Delta$ because the kernel is $1$-Lipschitz.

A second bound follows by writing
\[
 (t-|x-y|)_+=\int_0^t\ind_{\{|x-y|<u\}}\dd u.
\]
For each $u$ the area lost from $D_x\cap B(x_0,u)$ is at most
$|B(x_0,u)\setminus B(x,u)|$. On each line parallel to $e$ the old
interval loses length at most $\Delta$, and the transverse range is
$2u$. Integrating $2u\Delta$ from zero to $t$ bounds the loss of
potential by $t^2\Delta$. Since $D_x\subset E$, we have proved
\[
 U_t(x)\geq W_b(t)-\min\{t^2,\pi b^2\}(|x|-r).
\]
Integration against $V_+\dd s/(6P)$ and the last bound in
\eqref{eq:averages} give \eqref{eq:lower}.
\end{proof}

\subsection{Two scales suffice}

\begin{proposition}\label{prop:margin}
For every $r_0<r<1/2$ and every $0<t\leq 1$,
\begin{equation}\label{eq:margin}
 L(t)-M(t)\geq \eta t^3,\qquad \eta=\frac{1}{2500}.
\end{equation}
\end{proposition}

\begin{proof}
For $0<t\leq T$, substitute $u=tv$ into \eqref{eq:disk} to obtain
\begin{equation}\label{eq:scaled}
 \frac{W_b(t)}{t^3}=
 \int_0^1 v(1-v)\left(\pi-2\arcsin\frac{tv}{2b}\right)\dd v.
\end{equation}
The error $\eps t^2$ in \eqref{eq:lower} becomes $\eps/t$ after
normalization. We first make the comparison at $\tau$ and use convexity
of $E$ to handle all smaller scales without this growing error.

\smallskip
\noindent\emph{The interval $0<t\leq\tau$.}
Since $\tau/(2b)<0.3$, the derivative of the arcsine gives
$\arcsin w\leq 3w/2$ throughout the range of arguments at $\tau$.
Using \eqref{eq:scaled} and $3.14<\pi$ yields
\begin{equation}\label{eq:small}
 \frac{W_b(\tau)}{\tau^3}-\frac{\eps}{\tau}
 \geq \frac{\pi}{6}-\frac{\tau}{8b}-\frac{\eps}{\tau}
 >\frac25>\frac{\pi}{8}+\eta.
\end{equation}
For $x\in\partial E$ we have
\[
 \frac{U_t(x)}{t^3}=\int_{(E-x)/t}(1-|z|)_+\dd z.
\]
The domains on the right decrease as $t$ increases because $E-x$
is convex and contains zero. Since the weight defining $L$ is
independent of $t$, \eqref{eq:lower} and \eqref{eq:small} imply
\[
 \frac{L(t)}{t^3}\geq\frac{L(\tau)}{\tau^3}
 >\frac{\pi}{8}+\eta\geq\frac{M(t)}{t^3}+\eta,
\]
where the last inequality follows from \eqref{eq:upper}.

\smallskip
\noindent\emph{The interval $T\leq t\leq 1$.}
The first distance moment of the disk of radius $b$ about a boundary
point is
\[
 \frac13\int_{-\pi/2}^{\pi/2}(2b\cos\beta)^3\dd\beta
 =\frac{32}{9}b^3.
\]
Dropping the positive part in the kernel therefore gives
\begin{equation}\label{eq:moment}
 W_b(t)\geq \pi b^2t-\frac{32}{9}b^3.
\end{equation}
Since $0.54<\pi b^2<T^2$, \eqref{eq:lower} yields the affine lower
bound $L(t)\geq \pi b^2t-32b^3/9-\eps T^2$. At $T$, the estimates
$3.14<\pi<22/7$ give
\begin{align}
 \pi b^2T-\frac{32}{9}b^3-\eps T^2
 &>3.14 b^2T-\frac{32}{9}b^3-\eps T^2
   =\frac{146373}{1000000},\label{eq:left}\\
 \frac34 T^3\left(\frac{\pi}{6}-\frac{T}{12}\right)
 &<\frac34 T^3\left(\frac{22}{42}-\frac{T}{12}\right)
   =\frac{4185}{28672}.\label{eq:right}
\end{align}
The lower estimate in \eqref{eq:left} exceeds the upper estimate in
\eqref{eq:right} by $184479/448000000>\eta$.
The lower bound has slope $\pi b^2>0.54$, whereas the upper bound
in \eqref{eq:slope} has slope $0.54$. It follows from
\eqref{eq:upper} and \eqref{eq:slope} that
$L(t)-M(t)>\eta\geq\eta t^3$ on this interval.

\smallskip
\noindent\emph{The interval $\tau\leq t\leq T$.}
By Lemma~\ref{lem:disks},
\[
 \frac{L(t)-M(t)}{t^3}\geq
 g(t):=\frac{W_b(t)}{t^3}-\frac{\eps}{t}
       -\frac34\left(\frac{\pi}{6}-\frac{t}{12}\right).
\]
The arcsine is convex on $[0,T/(2b)]$, so \eqref{eq:scaled} is
concave in $t$. As $-\eps/t$ is also concave, $g$ is concave.
At $\tau$, \eqref{eq:small} gives $g(\tau)>\eta$. At $T$, the
displacement term in $T^3g(T)$ is exactly $-\eps T^2$. Thus
\eqref{eq:moment}--\eqref{eq:right} give $T^3g(T)>\eta$ and in
particular $g(T)>\eta$. Concavity now gives \eqref{eq:margin}
throughout the remaining interval.
\end{proof}

\section{Energy differences and positive mixtures}\label{sec:conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By \eqref{eq:first}, Proposition~\ref{prop:margin} and \eqref{eq:mass},
\[
 \frac{\mathrm d}{\mathrm dr}J_t(E_r)
 \geq 12P\eta t^3
 \geq 2\eta t^3 A'(r)>0\qquad (r_0<r<1/2).
\]
By Lemma~\ref{lem:variation}, continuity at the endpoints gives
\begin{equation}\label{eq:family}
 J_t(E_r)-J_t(R)\geq 2\eta t^3\bigl(A(r)-|R|\bigr)
 \qquad (r_0\leq r\leq 1/2).
\end{equation}

It remains to account for the area lost in passing from $K$ to $S$.
For $x\in K$ and $0\leq u\leq 1$, convexity and the diameter bound
give $x+u(K-x)\subset K\cap B(x,u)$. Hence
\[
 \int_K (t-|x-y|)_+\dd y
 =\int_0^t |K\cap B(x,u)|\dd u
 \geq |K|\frac{t^3}{3}.
\]
In the difference $J_t(K)-J_t(S)$ we may keep just the pairs in
$(K\setminus S)\times K$. Since $|K|\geq A(r)\geq |R|>6\eta$,
\[
 J_t(K)-J_t(S)\geq \frac{t^3}{3}|K|\bigl(|K|-|S|\bigr)
 \geq 2\eta t^3\bigl(|K|-A(r)\bigr).
\]
Adding \eqref{eq:family} and using \eqref{eq:reduction} from
Proposition~\ref{prop:angular} proves \eqref{eq:main}.
If $r>r_0$, the strict increase of $A$ gives
$|K|\geq A(r)>|R|$. At $r=r_0$ the rigidity assertion
\eqref{eq:rigidity} applies. Conversely, every rigid motion preserves
the energy.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:kernels}]
Put $k(v)=-f'_+(v)$ for $0<v<1$. By convexity and monotonicity,
$k$ is nonnegative, nonincreasing and right continuous, with finite
limit $k(1-)$. Its Stieltjes measure of decrease on $(0,1)$, extended
by an atom of mass $k(1-)$ at $1$, satisfies
\[
 \mu((u,v])=k(u)-k(v)\quad(0<u<v<1),\qquad
 \mu((v,1])=k(v).
\]
In particular $\mu$ is finite on every interval bounded away from zero.
Monotonicity gives $f(1-)\geq f(1)$, and the convex chord bound from
any interior point to $1$ gives the reverse inequality. On compact
interior intervals $f$ is absolutely continuous with derivative $-k$
almost everywhere. Letting the upper endpoint tend to $1$ and using
Tonelli's theorem gives
\begin{equation}\label{eq:mixture}
 f(u)=f(1)+\int_u^1 k(v)\dd v
     =f(1)+\int_{(0,1]}(t-u)_+\dd\mu(t)
 \qquad (0<u\leq 1).
\end{equation}

For $D=K$ or $R$, the diagonal is null and all pair distances are at
most one. The potential at any point in $D$ is bounded by
$2\pi\int_0^1 u f(u)\dd u$. Thus the energies are finite and Tonelli's
theorem applied to \eqref{eq:mixture} yields
\begin{align*}
 \energy_f(D)&=f(1)|D|^2+\int_{(0,1]}J_t(D)\dd\mu(t),\\
 \int_0^1 u f(u)\dd u&=\frac{f(1)}{2}
                    +\frac16\int_{(0,1]}t^3\dd\mu(t).
\end{align*}
Subtracting the energy identities and applying \eqref{eq:main} bounds
the difference from below by
\[
 (|K|-|R|)\left[
    f(1)(|K|+|R|)+\frac{1}{1250}\int_{(0,1]}t^3\dd\mu(t)
 \right].
\]
Since $|K|+|R|\geq 2|R|>3/1250$, the second identity gives
\eqref{eq:general}. If $f$ is nonzero then $\int_0^1 u f(u)\dd u>0$,
so uniqueness follows from the strict area comparison above. Finally,
$u^{-s}$ is decreasing and convex for $s>0$, and its radial integral
is finite exactly when $s<2$ in this range.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}

\end{document}